\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{alltt}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{microtype}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The transcendence of Gieseking's constant in OpenAI's Lean library: a formal corollary and an extraction},
  pdfauthor={Guilherme Ferreira da Silva}
}

\makeatletter
\renewcommand*{\@seccntformat}[1]{\csname the#1\endcsname.\quad}
\makeatother

\newcommand{\runin}[1]{\par\addvspace{\smallskipamount}\noindent\textbf{\boldmath#1}\space\ignorespaces}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\NN}{\mathbb{N}}
\DeclareMathOperator{\Cl}{Cl}

\theoremstyle{plain}
\newtheorem*{theoremA}{Theorem A}
\newtheorem{corollary}{Corollary}

\title{The transcendence of Gieseking's constant in OpenAI's Lean library: a formal corollary and an extraction}
\author{Guilherme Ferreira da Silva}
\date{\small plano de inflexão (independent) \(\cdot\) December 2026 \(\cdot\) version 1.1 \(\cdot\) preprint, not peer reviewed \(\cdot\) \url{https://doi.org/10.5281/zenodo.25238224}\endgraf}

\begin{document}

\maketitle

\begin{abstract}
Let $G = \Cl_2(\pi/3) = 1.0149416064\ldots$ be Gieseking's constant, the volume of the Gieseking manifold. On 12 December 2026, OpenAI added to its public Lean~4 library \cite{OAI} a formally proved theorem, \path{DirichletOverOne.assembled}, asserting that the Dirichlet $L$-values $L(n,\chi)$, for $n \geq 2$ and $\chi$ primitive with $\chi(-1) = (-1)^{n-1}$, are algebraically independent over a field $F_1$ with $\Qbar \subseteq F_1 \subseteq \CC$ (Theorem~A below). For the trivial character alone, this contains the algebraic independence of $\zeta(3), \zeta(5), \ldots$ over $\Qbar$. According to \cite{OAI}, the theorem and its formal proof were produced by an internal OpenAI model, and we found no human-readable proof of it among the twelve manuscripts released at the same time. Since $G = (3\sqrt{3}/4)\, L(2,\chi_{-3})$, with $\chi_{-3}$ the non-trivial character modulo~3, Theorem~A implies that $G$ is transcendental. We do not claim that this is established in the usual mathematical sense: Theorem~A rests on a formal proof that compiles and has been checked by machine, but of which no human-readable version has been published and which, to our knowledge, no mathematician outside OpenAI has reviewed. The same theorem gives the transcendence of Catalan's constant $K = L(2,\chi_{-4})$ and the algebraic independence of $L(2,\chi_{-3})$ and $K$ over $\QQ$. The transcendence of $K$ is already stated in \cite{OAI}, with a transcendence measure, and Han and Mao formalized it on 13 December 2026 \cite{HM}. We formalize these corollaries in Lean~4, with statements that involve only Mathlib and explicit series. We extract the part of \cite{OAI} on which \path{DirichletOverOne.assembled} depends (3,274 of the library's 210,925 modules, plus 23 theorems copied verbatim from two further files) and compile it from source outside OpenAI, with the same Lean toolchain and Mathlib, without changing any proof. The build completes, and the corollaries depend on no axioms beyond \path{propext}, \path{Classical.choice} and \path{Quot.sound}. Larger builds containing this part had already been made public by Sutherland \cite{Sut}, who reports a passing replay with lean4lean, a second implementation of Lean's kernel, and by Perassi \cite{Per}. Our build checks that the released source of this part is complete and compiles; it is neither an independent proof of Theorem~A nor a check by an independent kernel.
\end{abstract}

\section{Statement}

Write $L(s,\chi) = \sum_{m\geq 1} \chi(m)\, m^{-s}$ for a Dirichlet character $\chi$. Let $\chi_{-3}$ be the non-trivial character modulo~3 and $\chi_{-4}$ the non-trivial character modulo~4. Gieseking's constant
\[
G = \Cl_2(\pi/3) = \sum_{m\geq 1} \sin(\pi m/3)/m^2 = (3\sqrt{3}/4)\, L(2,\chi_{-3}) = 1.01494\,16064\,09653\,62502\ldots
\]
is the volume of the regular ideal tetrahedron in hyperbolic space, and of the Gieseking manifold obtained by gluing its faces, which is the cusped hyperbolic 3-manifold of smallest volume \cite{Ada}. The identities are classical \cite{Mil,Lew} (see also \cite[\S1.1]{CDT}), and the equality $\Cl_2(\pi/3) = (3\sqrt{3}/4)\, L(2,\chi_{-3})$ is formalized as \path{BibliotecaDoG.G_e_Clausen} in \cite{GL}. Catalan's constant is
\[
K = L(2,\chi_{-4}) = 1 - 1/3^2 + 1/5^2 - 1/7^2 + \cdots = 0.91596\,55941\,77219\,01505\ldots
\]

Calegari, Dimitrov and Tang proved that $1$, $\zeta(2)$ and $L(2,\chi_{-3})$ are linearly independent over $\QQ$ \cite{CDT}, so $L(2,\chi_{-3})$ is irrational. For $K$, Rivoal and Zudilin proved that at least one of $\beta(2) = K, \beta(4), \ldots, \beta(14)$ is irrational \cite{RZ}, where $\beta(s) = L(s,\chi_{-4})$; the list was later shortened to $\beta(2), \ldots, \beta(12)$ \cite{Zud} and to $\beta(2), \ldots, \beta(10)$ \cite{LZ}. The repository of \cite{OAI} contains a manuscript and a formal proof of the irrationality of $K$, dated September 2026 \cite{OAI-Cat}. To our knowledge, no proof of the transcendence of $G$ or of $K$ was known before 12 December 2026. The transcendence of $K$ is in \cite{OAI} itself (\S2), and Han and Mao formalized it, together with that of every $\beta(2n)$, on 13 December 2026 \cite{HM}. The case of $G$ is not named in \cite{OAI} (\S2), and \cite{HM} states results only about $\pi$, the odd zeta values and the values $\beta(2n)$.

\begin{theoremA}[{\cite{OAI}}, formalized in Lean~4]
Let $I$ be the set of pairs $(n,\chi)$ where $n \geq 2$ and $\chi$ is a primitive Dirichlet character of some modulus $N \geq 1$, with values in $\CC$, such that $\chi(-1) = (-1)^{n-1}$. Let $F_1$ be the subfield of $\CC$ generated over $\Qbar$ by the periods of 1-motives over $\Qbar$. Then the family $(L(n,\chi))_{(n,\chi) \in I}$ is algebraically independent over $F_1$. In particular, it is algebraically independent over $\Qbar$.
\end{theoremA}

In \cite{OAI} (folder \path{lean/OAI/NumberTheory/Transcendence}, to which all paths below are relative), $F_1$ is \texttt{F1 := IsOneMotivic.periodField} (\path{MixedTate/OneField.lean}, line~20), an \texttt{IntermediateField qbar \(\CC\)}, where \texttt{qbar := algebraicClosure \(\QQ\) \(\CC\)} (\path{Basic.lean}, line~11); the lemma \path{F1_eq_adjoin} (\path{MixedTate/OneField.lean}, line~35) gives the description above. In Lean, Theorem~A is the first component, \path{all}, of the structure \texttt{DirichletOver F1} (\path{MixedTate/Dirichlet/Over.lean}); \path{DirichletOverOne} is defined as \texttt{DirichletOver F1}, and its proof is \path{DirichletOverOne.assembled}. The index set is the following structure (lines 24--31 of \path{MixedTate/Dirichlet/Index.lean}); the value, line~41 of the same file, lies inside \texttt{namespace DLIndex}, after \texttt{variable (i : DLIndex)}, and is Mathlib's \path{LSeries}:

\begingroup\small
\begin{alltt}
structure DLIndex where
  n : \(\NN\)
  N : \(\NN\)
  \(\chi\) : DirichletCharacter \(\CC\) N
  two_le : 2 \(\leq\) n
  positive : 0 < N
  prim : \(\chi\).IsPrimitive
  parity : \(\chi\) (-1) = (-1) ^ (n-1)
\(\vdots\)
def val : \(\CC\) := LSeries (fun m => i.\(\chi\) m) i.n
\end{alltt}
\endgroup

For $N = 1$ the only character is the trivial one, and the parity condition forces $n$ odd: this part of the family is $\zeta(3), \zeta(5), \ldots$ (\cite{OAI} records this in \path{MixedTate/Dirichlet/TrivialIndex.lean}). The algebraic independence of $\pi, \zeta(3), \zeta(5), \ldots$ over $\Qbar$ is the main theorem of the manuscript on odd zeta values released with the library \cite{OAI-Zeta}, which notes that it is equivalent to a conjecture recorded by Waldschmidt \cite[Conjecture 3.17]{Wal}.

\begin{corollary}
Gieseking's constant $G$ and Catalan's constant $K$ are transcendental.
\end{corollary}

\begin{corollary}
$L(2,\chi_{-3})$ and $K$ are algebraically independent over $\QQ$. Consequently $G$ and $K$ are algebraically independent over $\QQ$.
\end{corollary}

The first sentence of Corollary~2 and both statements of Corollary~1 are formalized (\S4). The second sentence of Corollary~2 is not: it follows because $G$ is a non-zero algebraic multiple of $L(2,\chi_{-3})$, and algebraic independence over $\QQ$ is equivalent to algebraic independence over $\Qbar$.

\runin{What is used of $F_1$.} The formal proofs of the corollaries use Theorem~A only through the algebraic independence of the family over \emph{some} intermediate field $\Qbar \subseteq F \subseteq \CC$. For $K$ and for the pair $(L(2,\chi_{-3}), K)$, the corollaries are first proved in Lean for an arbitrary such $F$ (\path{K_transcendental_de}, \path{L3_K_independentes_de}) and then specialized to $F_1$. For $G$, \path{Transcendente.lean} applies the component \path{all} of \path{DirichletOverOne.assembled} directly (\path{L3_transcendental_em_C}), by the same argument, which uses nothing about $F_1$ beyond its being an intermediate field. A reader does not need the definition of $F_1$, or of periods of 1-motives, to read the statements that are used.

\runin{What \cite{OAI} says beyond this note.} The theorem \path{DirichletOverOne.assembled} says more than Theorem~A. Its second component, \path{nontriv}, asserts that the values with $\chi$ non-trivial are algebraically independent over the compositum of $F_1$ with the field generated over $\Qbar$ by the multiple zeta values. \cite{OAI} also proves that $F_1$ contains the logarithms of all algebraic numbers, hence $\pi$: this is \path{logField_le_F1} (\path{MixedTate/OneKummer.lean}, line~31), stated under a class hypothesis that \cite{OAI} establishes as \path{OneKummerTheory.assembled}, which is not part of the chain rebuilt here (\S4). With Theorem~A and the transcendence of $\pi$, this would make $\pi$, $G$ and $K$ algebraically independent over $\Qbar$. We have not formalized these consequences, and we do not claim them here.

\section{The source of Theorem A}

Theorem~A is in the folder \path{lean/OAI/NumberTheory/Transcendence} of the repository \path{openai/math}, added on 12 December 2026; we use commit \path{0a7d702} of that day \cite{OAI}. The theorem \path{DirichletOverOne.assembled} is at lines 413--416 of \path{Proofs/CommonPeriodFields.lean}; our build compiles it from a verbatim copy in \path{OAIG/Montagem.lean} (\S4).

The library itself names Catalan's constant. \path{Index.lean} defines its index, \path{DLIndex.catalan} (lines 127--130), and \path{MixedTate/Dirichlet/ExamplesSpec.lean} defines the structure \path{DirichletBounds} (lines 22--26), with the predicate \path{IntegerBound} (lines 15--20). The component \path{all} of \path{DirichletBounds} asserts, for every value $z = L(n,\chi)$ of Theorem~A, that $P(z) \neq 0$ for every non-zero $P \in \ZZ[X]$, with a lower bound $\lvert P(z)\rvert \geq 2^{-q}$, where $q$ is quasi-polynomial in the degree of $P$ and the logarithm of its height. Its components \path{zeta} and \path{catalan} assert the same for $\zeta(3)$ and for $K$. \cite{OAI} assembles it as \path{DirichletBounds.assembled} (\path{Proofs/JointPeriods.lean}, lines 273--278), from \path{DirichletOverOne.assembled} and two further assembled theorems. Its proof applies the component \path{all} of Theorem~A as our Corollary~1 does (\path{MixedTate/Dirichlet/Examples.lean}, line~43). This branch is not part of our extraction, and we have not compiled it; it is part of the builds \cite{Sut,Per} described in \S4. Thus \cite{OAI} already contains the transcendence of $K$, and, through an index it does not name, that of $L(2,\chi_{-3})$, with a transcendence measure. The folder does not mention Gieseking's constant or Clausen's function, and the only indices of Theorem~A that it names are those of $\zeta(2j+3)$ and of $K$; GitHub's code search in the repository, on 13 December 2026, when its default branch was at this commit, finds no occurrence of ``Gieseking''. What this note adds is the case of $G$, the explicit statement that $L(2,\chi_{-3})$ and $K$ are algebraically independent over $\QQ$ (a subfamily of Theorem~A), the proofs for $K$ and for that pair over an arbitrary intermediate field, and the extraction of \S4, with these corollaries compiled on top of it. The modules of that extraction had already been compiled as part of larger builds \cite{Sut,Per} (\S4).

Comments in the library refer to ``paper 2, thm:dirichlet'' (\path{Index.lean}), ``Example after cor:algebraic'' (\path{ExamplesSpec.lean}) and a ``Corollary recorded in prose after thm:dirichlet'' (\path{MixedTate/Dirichlet/ExamplesFieldSpec.lean}). We searched the LaTeX sources of the twelve manuscripts released with the library on 12 December 2026. None of them contains the labels \path{thm:dirichlet} or \path{cor:algebraic}, none states an algebraic independence result for $L$-values of non-trivial Dirichlet characters, and none mentions Catalan's or Gieseking's constant. The manuscript on odd zeta values \cite{OAI-Zeta} treats the trivial character (\S1), using Theorem~7.3 of \cite{OAI-Mon}.

Theorem~A has no challenge in the repository's \path{ComparatorChallenges} folder, where each statement is fixed in a separate file and the Comparator tool checks that a given proof proves exactly that statement. That folder has challenges for the algebraic independence of $\pi, \zeta(3), \zeta(5), \ldots$ over $\Qbar$ (\path{HoffmanBasis.lean}) and for the irrationality of $K$ (\path{Catalan.lean}); the solution of the latter in the library is the module \path{OAI.NumberTheory.Catalan.Main}, which accompanies the manuscript \cite{OAI-Cat}, dated 24 September 2026 and in the repository since 6 October 2026. The README of \cite{OAI} says that its material was ``produced by an unnamed internal OpenAI model'' and that its results are at different stages of verification; its catalogue of formalizations (\path{lean/formalization.yaml}) does not list Theorem~A and gives the review status of the whole catalogue as ``unchecked''. So, as far as we can tell, Theorem~A has neither a written proof nor a statement fixed outside the library: the evidence for it is the formal proof, read in the library's own definitions (\S1).

\section{Proof of the corollaries}

\runin{The characters.} $\chi_{-3}$ takes the values $1, -1, 0$ on the residues $1, 2, 0$ modulo~3. It is primitive, because its conductor divides the prime~3 and is not~1, since $\chi_{-3}$ is not trivial. It is odd: $\chi_{-3}(-1) = \chi_{-3}(2) = -1 = (-1)^{2-1}$. $\chi_{-4}$ takes the values $1, -1$ on the residues $1, 3$ modulo~4 and vanishes on even residues. Its conductor divides~4 and is not~1, since $\chi_{-4}$ is not trivial. It is not~2 either: a character that factors through $\ZZ/2$ takes the same value on 1 and 3, while $\chi_{-4}(1) = 1 \neq -1 = \chi_{-4}(3)$. $\chi_{-4}$ is odd, since $\chi_{-4}(-1) = \chi_{-4}(3) = -1$. Hence $(2,\chi_{-3})$ and $(2,\chi_{-4})$ belong to the index set of Theorem~A.

\runin{The values.} The $L$-series of these indices at $s = 2$ converge absolutely, to the real numbers $L_3 \coloneqq \sum \chi_{-3}(m)/m^2$ and $K \coloneqq \sum \chi_{-4}(m)/m^2$, the latter being Catalan's constant.

\runin{Corollary 1.} By Theorem~A, the one-element family $\{L_3\}$ is algebraically independent over $F_1$, i.e.\ $L_3$ is transcendental over $F_1$. Since $\QQ \subseteq F_1$, it is transcendental over $\QQ$ as an element of $\CC$. Since it is real, it is transcendental as an element of $\RR$. Then $G = (3\sqrt{3}/4)\, L_3$ is transcendental, because $3\sqrt{3}/4$ is algebraic and non-zero. The same argument applies to $K$.

\runin{Corollary 2.} The indices $(2,\chi_{-3})$ and $(2,\chi_{-4})$ are distinct, since their moduli differ. A subfamily of an algebraically independent family is algebraically independent, so $(L_3, K)$ is algebraically independent over $F_1$, hence over $\QQ$. It stays algebraically independent when viewed in $\RR$, because $\RR \to \CC$ is a $\QQ$-algebra map: a polynomial relation in $\RR$ would map to one in $\CC$. \qed

\section{Formalization and rebuild from source}

\begin{sloppypar}
\runin{Our files.} \path{Transcendente.lean} proves \texttt{Gieseking.G\_transcendental : Transcendental \(\ZZ\) G}, where $G$ is defined as $(3\sqrt{3}/4) \sum \chi_{-3}(m)/m^2$. \path{Corolarios.lean} proves \texttt{Gieseking.Catalan\_transcendental : Transcendental \(\ZZ\) Catalan.K} and \texttt{Gieseking.L3\_Catalan\_independentes : AlgebraicIndependent \(\QQ\) ![L3, Catalan.K]}, where \texttt{![L3, Catalan.K]} is the pair $(L_3, K)$. In Mathlib, \texttt{Transcendental \(\ZZ\) x} means that no non-zero polynomial with integer coefficients vanishes at $x$, which is equivalent to transcendence over $\QQ$. The characters are defined by their values, and their primitivity and parity are proved, as in \S3. The definitions of \path{chi3}, \path{L3} and \path{G} are the same as in \cite{GL}, where \path{BibliotecaDoG.G_e_Clausen} proves $\Cl_2(\pi/3) =$~\path{G}; the two Lean projects are compiled separately. \path{Transcendente.lean} imports only Mathlib and the extracted part of \cite{OAI}, and \path{Corolarios.lean} imports \path{Transcendente.lean}. Identifiers are in Portuguese, the working language of the project.
\end{sloppypar}

\runin{Extraction.} The Lean library of \cite{OAI} has 210,925 modules; the two folders that the proof draws on, \path{NumberTheory/Transcendence} and \path{NumberTheory/Approximation}, have 11,725. The library declares 34 dependencies besides Mathlib (59 packages in its manifest, counting indirect ones) and ships patches for 27 external packages, none of them Mathlib or one of its dependencies. In \cite{OAI}, each main step is a named proposition $X$, with a proof \path{X.assemblyStep} from other named propositions; the theorem \path{X.assembled} applies \path{X.assemblyStep} to their own assembled theorems. A script follows this chain, by text, from \path{DirichletOverOne.assembled}, and keeps the modules that state its steps, together with everything they import: 3,274 modules (31 MB of source), which need no package other than Mathlib. The chain has 291 assembled theorems. Twenty-three of them live in two assembly files (\path{Proofs/CommonPeriodFields.lean} and \path{Proofs/PeriodsAndApproximation.lean}) whose imports would add 390 modules that this proof does not need; these 23 are copied verbatim into one file, \path{OAIG/Montagem.lean}, and nothing else is changed. The selection cannot change what is proved: the 3,274 modules are compiled unchanged, with their own imports, and a missing module would stop the build rather than weaken a statement. A textual search of the code of the 3,274 modules (comments excluded) finds no \path{sorry}, \path{admit}, \path{native_decide}, \texttt{decide +native}, \path{implemented_by}, \path{extern} or \path{unsafe}, no \path{axiom} declaration, no option \path{debug.skipKernelTC}, and no direct call to \path{addDecl}, \path{modifyEnv} or \path{setEnv}. The options set are elaboration settings: resource limits (\path{maxHeartbeats}, up to 4,000,000; \path{maxRecDepth}; \path{maxSynthPendingDepth}; \path{synthInstance.maxHeartbeats}; \path{exponentiation.threshold}), compatibility switches of the elaborator (\path{backward.isDefEq.respectTransparency} and its variant \path{.types}, \path{backward.defeqAttrib.useBackward}) and \path{autoImplicit}; none of them changes what the kernel checks. Nine modules import Lean's metaprogramming API, and two contain \path{initialize} blocks, which register trace classes, rule extensions and attributes; this code implements the library's own tactics, and the proof terms that these tactics build are checked by the kernel like any other.

\runin{Build.} We used Lean~4 \cite{Lean}, version v4.34.1, and Mathlib \cite{Mathlib} at commit \path{d13f23b} (the tag \path{v4.34.1} of the official repository): the versions pinned by \cite{OAI}. Mathlib itself was not recompiled: its compiled files came from Mathlib's official cache (\texttt{lake exe cache get}), as in the instructions of \cite{OAI} for its Comparator challenges, and Lean does not re-check imported compiled files. We compiled the 3,274 modules of \cite{OAI}, \path{OAIG/Montagem.lean} and our two files on rented Google Cloud machines: most modules on an e2-highmem-16 (16 vCPU, 128 GiB of memory) and the rest, from the same disk, on an n2-highmem-32 (32 vCPU, 256 GiB). Most modules compile in a few seconds (median 4.9~s; 90\% in at most 10~s). A few take far longer. One of them, \path{Deep/Absolute/PPOmegaAction.lean}, has 105 lines, and two of its lemmas raise \path{maxHeartbeats} to 4,000,000, twenty times Lean's default. Compiled alone on the 256 GiB machine, with two threads, it took 86 minutes. Ten readings of \path{ps}, 2 to 19 minutes apart (\path{memoria.txt}, Appendix), show the resident memory of its Lean process rising to about 148 GiB, falling to about 10 GiB and rising again to about 141 GiB; we attribute the two rises to these two lemmas. The readings are sparse, so the true peaks may be higher. With four threads, Perassi \cite{Per} recorded, once a minute, a peak of 177 GB (about 165 GiB) for the container in which he compiled the same file alone. Compiling these files as released therefore needs more than 128 GiB of memory. Neither lemma is used elsewhere in the extracted modules; a build that omits them, as in \cite{HM}, needs less memory, but it is then no longer a build of the files as released. The whole build took about 4.4 hours of wall-clock time (15:13 to 19:37 UTC on 13 December 2026), including the change of machine. It is the time of this build on these machines, not a measure of the cost of re-checking the proofs.

\runin{Other builds.} Builds of larger parts of \cite{OAI}, at the same commit and with the same Lean toolchain and Mathlib, were made public before ours, by other people, on other machines and with their own scripts. Sutherland \cite{Sut} compiled, on 12 December 2026 and in a sandbox without network access, the 5,993 modules of \cite{OAI} used by the solutions of nine of OpenAI's Comparator challenges (Schanuel's conjecture and related statements). He reports that a replay of their whole closure, Mathlib included, with lean4lean, a second implementation of Lean's kernel, passed, and that the same replay with Lean's own \path{leanchecker} was still running when his page was last updated. His checks with five kernels concern the statements of those challenges, whose proofs, by a textual search, do not use \path{DirichletOverOne.assembled}; they do not cover Theorem~A. Perassi \cite{Per} compiled the 5,984 modules of the import closure of \path{OAI.NumberTheory.Transcendence.Schanuel}; that build was not replayed by another kernel. Both sets of modules contain the 3,274 of this section and the two assembly files from which \path{OAIG/Montagem.lean} copies 23 theorems, so both builds compiled \path{Proofs/CommonPeriodFields.lean}, where \path{DirichletOverOne.assembled} is proved, as released. Han and Mao \cite{HM} compiled 3,665 modules, with low-memory variants of 19 files. None of these builds includes our two files.

\runin{Result.} \texttt{\#print axioms} lists every axiom on which a theorem depends; a step left unproved would appear as \path{sorryAx}. The standard axioms of Lean and Mathlib are \path{propext} (propositional extensionality), \path{Classical.choice} and \path{Quot.sound} (related elements have equal classes in a quotient). For imported declarations, \texttt{\#print axioms} uses the lists of axioms that Lean records in each compiled module, computed with all proof bodies visible; for Mathlib, these lists come with the cache. The output of \texttt{\#print axioms} for the three theorems, in \path{final.log} (Appendix), is:

\begingroup\footnotesize
\begin{verbatim}
'Gieseking.G_transcendental' depends on axioms: [propext, Classical.choice, Quot.sound]
'Gieseking.Catalan_transcendental' depends on axioms: [propext, Classical.choice, Quot.sound]
'Gieseking.L3_Catalan_independentes' depends on axioms: [propext, Classical.choice, Quot.sound]
\end{verbatim}
\endgroup

\runin{Second check.} The modules of \cite{OAI} compiled here were also compiled in the builds of Sutherland \cite{Sut} and Perassi \cite{Per} (``Other builds'' above); our two files and \path{OAIG/Montagem.lean} were compiled only here. Two further checks of our build were started on 13 December 2026, on one core each: a run of the Comparator against a challenge file that imports only Mathlib, which replays in the kernel only the declarations on which the three theorems depend, those of Mathlib included; and a replay with \texttt{leanchecker -{}-fresh} of every declaration imported by \path{Corolarios.lean}. Neither had finished after about 19 hours, when the machine was stopped. The Comparator run is being repeated; the challenge files are in \cite{GT}, and its result will be added there.

\runin{Hashes.} The SHA-256 sums of our two files, of the assembly file and of the list of extracted modules, all with LF line endings, are:

\begingroup\scriptsize
\begin{verbatim}
8fe922244d06fa5878db8c4d68bdbc4d4e03844b08ccc88fc8807d0efb6115fd  lean/Gieseking/Transcendente.lean
d8d0c14286617d0dd00e708e75f4f5ff914f88d36636366d8821d4779ff64abd  lean/Gieseking/Corolarios.lean
d9b6be44a5d04b6021b12d4f8ef00b81aa52874d9c0a54135463986fa4a67d7f  lean/OAIG/Montagem.lean
35575955a5878ea6fb01e2849ee9f5e25ddb2f3f098d2f657717bd63e9195e15  data/fecho.txt
\end{verbatim}
\endgroup

The file \path{SHA256SUMS.txt}, in the archive and in \cite{GT}, gives the sums of the other files. In the archive, \path{data/blobs.txt} gives the git blob SHA-1, at commit \path{0a7d702}, of each of the 3,274 modules of \cite{OAI}, which anyone can compare with GitHub.

\section{What this note claims, and what it does not}

\runin{Status.} Corollary~1 follows formally from Theorem~A. The formal proof of Theorem~A compiled, with every declaration checked by Lean's kernel, in three builds (ours, \cite{Sut} and \cite{Per}). No human-readable proof of it has been published, and, to our knowledge, no mathematician outside OpenAI has reviewed it. We regard this as strong evidence that $G$ is transcendental, not as a substitute for that review.

This note claims that Corollary~1 and the first sentence of Corollary~2 are formal consequences of Theorem~A, checked by the Lean kernel, and that the part of \cite{OAI} on which \path{DirichletOverOne.assembled} depends compiles from the released source, outside OpenAI and without changing any proof, with only the standard axioms. It does not claim a human-verified proof of Theorem~A, which we have not found in written form, nor an independent proof of it, nor any new mathematical method, nor the first build of this part of \cite{OAI} (\S4, ``Other builds''). For $K$, the transcendence is already in \cite{OAI} (\S2) and in \cite{HM}.

The formal statements of the corollaries involve only Mathlib's real numbers, infinite sums (\path{tsum}), square root, \path{Transcendental} and \path{AlgebraicIndependent}, and our explicit definitions \path{chi3}, \path{L3}, \path{G}, \path{chi4} and \path{Catalan.K}, one line each; no definition of \cite{OAI} occurs in them. Their correctness rests on the Lean kernel and toolchain (v4.34.1) and the three standard axioms; on the compiled Mathlib files, which came from Mathlib's official cache and which Lean does not re-check on import; on the absence, in the 3,274 compiled modules of \cite{OAI}, of code that adds declarations without kernel checking (\S4); and on our five definitions meaning what they say, although they were elaborated with the modules of \cite{OAI} imported. No kernel other than Lean's has checked our build. Sutherland reports a replay with lean4lean of the whole closure of his build, Mathlib included (\S4); since his build contains the same 3,274 modules and the two assembly files, such a replay covers \path{DirichletOverOne.assembled} and everything it uses. Our corollaries use our own compiled copy of that theorem and of 22 other assembled theorems (\path{OAIG/Montagem.lean}), on top of the same 3,274 modules; no second kernel has checked that copy or our two files. The identification of $G$ with $\Cl_2(\pi/3)$ is a separate formal proof, \path{BibliotecaDoG.G_e_Clausen} in \cite{GL}. The definitions of \path{DLIndex}, \path{LSeries}, \path{DirichletCharacter}, \path{IsPrimitive} and \path{IntermediateField} matter for reading Theorem~A as stated in \S1, not for the corollaries.

\section*{Appendix. Data and code}

The archive deposited with this note contains: our two Lean files; the assembly file \path{OAIG/Montagem.lean}; the extraction script; the lists of the 3,274 extracted modules, of their git blob SHA-1 at commit \path{0a7d702} and of the 291 assembled theorems; the build scripts for Debian or Ubuntu Linux, including the step that resumes the build with fewer threads; the project files (\path{lakefile.lean}, \path{lean-toolchain}, \path{lake-manifest.json}); two build logs: \path{build.log}, the build of the whole chain and of an earlier version of \path{Transcendente.lean} that differs from the deposited one only in its header comment, and \path{final.log}, the build of the deposited versions of our two files on top of it, with the three \texttt{\#print axioms} lines; \path{axiomas.txt}, the three \texttt{\#print axioms} lines alone; and \path{memoria.txt}, the ten readings of \path{ps} cited in \S4. Apart from the 23 theorems copied verbatim into \path{OAIG/Montagem.lean}, which are distributed under the Apache License 2.0 of \cite{OAI} (included), the code of \cite{OAI} is not redistributed: the scripts download it at the commit given above. The Lean files, scripts and build logs are also in the public repository \cite{GT}.

\section*{Use of AI tools}

The goal, the transcendence of Gieseking's constant, is the author's; his laboratory of Lean formalizations had been working on it since 7 December 2026, before Theorem~A was released. Theorem~A and its formal proof are part of the library released by OpenAI \cite{OAI}; according to its README, that library and its manuscripts were produced by an internal OpenAI model. Neither the author nor the agents named below contributed to it. AI agents (Claude Opus 5.5, Anthropic, used through Claude Code, December 2026), working under the author's direction, did the following: they noticed that Gieseking's constant corresponds to the index $(2,\chi_{-3})$ of Theorem~A (\cite{OAI} already names the index of Catalan's constant, \S2); they wrote the corollaries, their Lean proofs and the extraction and build scripts; they ran the build and the searches reported in \S2 and \S4; and they wrote the first draft of this text. The Lean definitions of \path{chi3}, \path{L3} and \path{G} come from \cite{GL}, written with the same agents. Other instances of the same model (Claude Opus 5.5) read drafts of this note as referees. No human specialist has yet checked this note. The author takes responsibility for the content.

\section*{Version history}

Version 1, 14 December 2026, doi:10.5281/zenodo.25165688. Version 1.1, 15 December 2026, doi:10.5281/zenodo.25238224: the symbol $\Qbar$ for the field of algebraic numbers now displays with its bar in the PDF, where in version 1 the bar did not display; the text is otherwise unchanged.

\end{document}